\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.03in,top=.87in,bottom=.91in]{geometry}
\usepackage{microtype,enumitem,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=teal!60!black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\setlist[enumerate]{leftmargin=1.7em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\e}{\mathrm e}
\newcommand{\Lapl}{\mathcal L}

\newcommand{\sinc}{\operatorname{sinc}}

\newcommand{\R}{\mathbb R}

\newcommand{\paperheading}[1]{\thispagestyle{plain}\begin{center}{\Large\bfseries #1\par}\vspace{6pt}Robert Barritz\par Prepared with substantive AI assistance\par{\small Preprint $\cdot$ Version 1 $\cdot$ 24 November 2026}\end{center}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\newcommand{\shorttitle}{Sharp windows and Beurling prime systems}
\hypersetup{pdftitle={Sharp windows for a one-sided Landau theorem and Beurling prime systems},pdfauthor={Robert Barritz}}
\begin{document}
\paperheading{Sharp windows for a one-sided Landau theorem\\and Beurling prime systems}
\noindent\textbf{Abstract.}
For a meromorphic Laplace transform, a one-sided estimate on arbitrarily late intervals $[U,U+H(U)]$ can exclude poles. We prove that the criterion holds for the full class exactly when $\liminf H(U)/U>0$. For every width with zero lower relative length, a smooth function with one prescribed positive pole can vanish on infinitely many of its test intervals. We realize the same obstruction in discrete Beurling prime systems with any prescribed finite set of zeros, counted with multiplicity. The Chebyshev error and a weighted prime-power error are small on the same intervals. The growing quiet windows force the integer-error exponent to be at least the rightmost zero abscissa $B>1/2$. The same zeros are compatible with a smaller integer error in the absence of such windows. A second construction attains this exponent, with an additional factor $(\log x)^{-1+\varepsilon}$, on a shorter range of widths.

\smallskip\noindent\textbf{Assurance status.}
The new results are provisional. Two AI reviewers reconstructed the written arguments, including the sufficient direction and the endpoint estimates. The Beurling constructions rely on the published discretization theorem of Broucke and Vindas. Exact arithmetic checks support specific finite identities. The infinite constructions and their asymptotic estimates rest on the written proofs. No human mathematical examination is recorded.

\section{What an interval can detect}
Write $u=\log x$ and $U=\log Y$. A logarithmic length of $\delta U$ corresponds to $[Y,Y^{1+\delta}]$. Alp\"oge and Claude's one-sided Landau theorem uses an estimate on arbitrarily late intervals of this form \cite{lean}. Shortening them raises a question even when the transform has only one pole.

Fix $0<\theta<1$. Take a real measurable $g$ on $[0,\infty)$ with $|g(u)|\le C\e^{2u}$. Its Laplace transform, initially defined for $\Re s>2$, is assumed meromorphic on $\Re s>0$, with simple poles and positive residues at real poles. Write
\[
 J_\theta(g;U,H)=\int_U^{U+H}\max(g(v),0)\e^{-\theta v}\,dv .
\]
Call the intervals \emph{quiet} if for every $\eta>0$ there are arbitrarily large $U$ with $J_\theta(g;U,H(U))\le\e^{\eta U}$. The positive part is measurable and locally integrable by the growth bound. It is the smallest nonnegative pointwise majorant used in the original criterion.

\begin{theorem}[Sharp prescribed width]\label{thm:bare}
Let $H:[1,\infty)\to(0,\infty)$ be finite valued. Quiet intervals exclude all poles with real part $>\theta$ for every such $g$ if and only if
\[
                    \liminf_{U\to\infty} H(U)/U>0 .
\]
If this lower limit is zero, for each $\theta<\beta<1$ there is a smooth real $g$ with $|g(u)|\le\e^{\beta u+o(u)}$ and with exactly one pole, at $\beta$, of residue $1$. The function is identically zero throughout $[U_n,U_n+H(U_n)]$ for some $U_n\to\infty$. One can instead prescribe the sole conjugate pair $\beta\pm i\gamma$, of residue $1/2$ at each, for any $\gamma>0$.
\end{theorem}

For example, $H(U)=U/\log(2+U)$ allows exact cancellation. Even a discontinuous rule that gives $H(U)=U$ except at isolated, very widely separated scales can fail the criterion. The width is supplied in advance and the starting locations of the quiet intervals are selected in the proof.

A Beurling prime system $\mathcal P$ consists here of a strictly increasing sequence of real numbers greater than one tending to infinity. Its integers are the formal products of these primes, counted with multiplicity, including $1$. Let $N(x)$ count these products up to $x$. The zeta function $\zeta_{\mathcal P}$ has the usual Euler product. Define
\[
 \psi(x)=\sum_{p^k\le x}\log p,\qquad R(x)=\sum_{p^k\le x}\log p\,(x/p^k-1),
 \qquad G(x)=R(x)-x\log x+cx .
\]
The constant $c$ is specific to the system. The second observable retains information beyond $\psi$ on a test interval because its centering depends on the entire tail.

\begin{theorem}[Two realizations of the same finite divisor]\label{thm:realize}
Let $H:[1,\infty)\to(0,\infty)$ be a finite-valued width rule. Fix a finite nonempty conjugation-invariant multiset $\mathcal Z$ in $0<\Re s<1$. Put $B=\max_{\rho\in\mathcal Z}\Re\rho$ and assume $B>1/2$. Each of the following constructions gives a discrete prime system whose zeta function on $\Re s>0$ has exactly the specified zeros with their multiplicities, and one simple pole at $1$. Write $a>0$ for its residue. In each system there are $c\in\R$ and $U_n\to\infty$ such that uniformly for $U_n\le u\le U_n+H(U_n)$,
\begin{equation}\label{quiet}
 |\psi(\e^u)-\e^u|+|G(\e^u)|\ll 1+u\log(2+u).
\end{equation}
\begin{enumerate}
\item If $\liminf H(U)/U=0$, the intervals in \eqref{quiet} can be enlarged to lengths at least $\sqrt{U_n}$. For every $\varepsilon>0$ one has $N(x)=ax+O_\varepsilon(x^{B+\varepsilon})$. The estimate $N(x)=ax+O(x^B)$ fails.
\item If $\liminf H(U)/\log\log(10+U)=0$, the intervals in \eqref{quiet} can be enlarged to lengths tending to infinity and
\[
 N(x)=ax+O_\varepsilon\bigl(x^B(1+\log x)^{-1+\varepsilon}\bigr)
 \qquad(\varepsilon>0).
\]
An estimate $N(x)=ax+O(x^\eta)$ with $\eta<B$ fails.
\end{enumerate}
\end{theorem}

The first construction changes a time function on far-apart blocks while making its transform perturbation entire. To realize the zeros arithmetically, we first specify the desired weighted error $G_0$, then differentiate to recover a positive density for primes. The second construction needs a different type of block. It makes the arithmetic perturbation small enough that the integer-count error can be estimated by comparing two systems which share actual primes. Proposition~\ref{prop:detect} explains the obstruction when the integer-error exponent is attained.

The range $\beta<1$ in Theorem~\ref{thm:bare} matches the strip of the arithmetic application. The counterexample construction only needs $\beta<2$ for its growth bound. In Theorem~\ref{thm:realize} the condition $B>1/2$ allows a contour to the right of the square-root discretization error and makes the weighted contribution from powers $k\ge2$ decay exponentially.

\para{Antecedents}
Kaczorowski and Pintz obtained signed oscillation on late power intervals under boundary-singularity hypotheses \cite{kp}. Popov and Solodov's Theorem~3 bounds both variation increments on $[(1-\varepsilon)u,u]$ under its rectangle hypotheses. Their Theorem~1 already varies a signed measure through an entire-transform perturbation with its prescribed poles intact \cite{popov}. Ingham--Karamata optimality examples also use the freedom left by entire continuation \cite{cal,chirp}. Theorem~\ref{thm:bare} specifies a smooth, exactly vanishing interval for a width given in advance. In Beurling theory, R\'ev\'esz's Theorem~5 assumes an integer-error exponent strictly below the given nonreal zero. His Theorem~8 and Broucke--Debruyne--R\'ev\'esz's Theorem~3.2 already construct systems with given zeros \cite{revesz,bdr}. In the latter theorem the Chebyshev function has a global expansion exhibiting the zero contributions, and the zeta function of the construction has an auxiliary positive pole. In their Theorem 3.2(2), with no additional prescribed poles, the integer error is $x^{1/2}\exp(O((\log x)^{2/3}))$. The intermediate comparison system of Section~5 also permits every integer-error exponent above $1/2$ with our finite divisor. Corollary~\ref{cor:quiet} identifies the additional obstruction from the growing quiet windows. Theorem~\ref{thm:realize} addresses simultaneous local suppression of those contributions and the behavior at the integer-error endpoint.

\section{Keeping a pole while erasing a window}\label{sec:bare}
A perturbation in a distant compact interval has an entire transform. The difficulty is summing infinitely many perturbations without introducing a new singularity. A high finite difference makes each transform small on every fixed disk. Truncating the inverse difference lets us prescribe its initial cells exactly.

\begin{proof}[Proof of Theorem \ref{thm:bare}]
\emph{The sufficient direction.}
Suppose $H(U)\ge\delta U$ eventually, where $\delta>0$ is fixed. We give a written version of the high-derivative argument of \cite{lean}. Write $\Phi=\Lapl g$. Its poles have real part at most $2$ by absolute convergence. For $\sigma>2$ put
\[
 T_k(t)=\frac{(-1)^k}{k!}\Phi^{(k)}(\sigma+it)
       =\int_0^\infty g(u)\frac{u^k\e^{-(\sigma+it)u}}{k!}\,du .
\]
Differentiation is justified on compact subsets of $\Re s>2$ by exponential domination. Let $P_k$ be the same real moment at $t=0$ with $g$ replaced by $g_+=\max(g,0)$. Then $T_k(0)\le P_k$ and $|T_k(t)|\le 2P_k-T_k(0)$, since $|g|=2g_+-g$.

Along quiet windows put $k=\lfloor\sigma(1+\delta/2)U\rfloor$. For all sufficiently large fixed $\sigma$ the part of $P_k$ outside $[U,(1+\delta)U]$ is $O_\sigma(\sigma^{-k})$. To see this, substitute $y=(\sigma-2)u$ in the bound supplied by $|g(u)|\le C\e^{2u}$. The resulting integral is at most $C(\sigma-2)^{-k-1}$ times the tail probability of a variable $Y_k$ with density $y^k\e^{-y}/k!$ on $y>0$. For some $0<d<1$ depending only on $\delta$, the omitted region lies outside $[(1-d)(k+1),(1+d)(k+1)]$ for every sufficiently large $\sigma$ and then $U$: the endpoint ratios tend, as $U$ and then $\sigma$ tend to infinity, to $1/(1+\delta/2)$ and $(1+\delta)/(1+\delta/2)$. The moment generating function is $(1-t)^{-k-1}$ for $t<1$. Applying Markov's inequality with $t=d/(1+d)$ and $t=-d/(1-d)$ bounds the two tails by $2\e^{-c_\delta(k+1)}$ in total, with $c_\delta=\min(d-\log(1+d),-d-\log(1-d))>0$. Choose $\sigma$ so large that $\sigma/(\sigma-2)<\exp(c_\delta)$. Inside the interval, $u^k\e^{-(\sigma-\theta)u}/k!\le(\sigma-\theta)^{-k}$. Consequently, for every $\eta>0$ there are arbitrarily large $U$ with
\begin{equation}\label{posmoment}
 P_k\le \e^{\eta U}(\sigma-\theta)^{-k}+O_\sigma(\sigma^{-k}).
\end{equation}

Suppose a pole has real part $>\theta$. Choose $\sigma$ as above so that distinct poles with unequal real parts lie at distinct distances from the real center $\sigma$. This excludes at most countably many choices, one per pair. At the real center, equal distances among distinct poles can then occur only for conjugates. Let $r_0$ be the lesser of $\sigma$ and the infimum of the distances from $\sigma$ to the poles. Every infimum strictly less than $\sigma$ is attained by discreteness inside the half-plane.

If $r_0<\sigma-\theta$ and a nearest pole is real, it is unique. Its positive residue $a$ gives $T_k(0)=a/r_0^{k+1}+O(R^{-k})$ for some $R>r_0$: subtract the pole and use Cauchy's estimate on a slightly larger circle inside $\Re s>0$ meeting no further poles. This contradicts $T_k(0)\le P_k$ and \eqref{posmoment} after choosing $\eta$ small, since $k/U\to\sigma(1+\delta/2)$.

In the other cases there is a center $\sigma+it$ with nearest-pole distance $r<\min(r_0,\sigma-\theta)$. If $r_0\ge\sigma-\theta$, center at the ordinate of a pole with real part $>\theta$. If $r_0<\sigma-\theta$, center at the ordinate of a nearest nonreal pole, strictly reducing its distance. Perturb $t$ slightly to ensure uniqueness of the new nearest pole while preserving the strict inequalities: poles with distinct ordinates give at most one forbidden $t$ per pair, and those with equal ordinates and unequal real parts have distinct distances since $\sigma>2$. Subtracting this simple pole in the Taylor expansion at the new center gives $|T_k(t)|\gg r^{-k}$ for all large $k$. At the real center Cauchy's estimate gives $|T_k(0)|=O(R^{-k})$ for any $r<R<r_0$. Now $|T_k(t)|\le 2P_k+|T_k(0)|$ contradicts \eqref{posmoment}, choosing $\eta<\sigma(1+\delta/2)\log((\sigma-\theta)/r)$. This proves the sufficient direction.

\emph{The converse.}
Suppose the lower limit is zero. For integers $n\ge3$, choose successively $U=U_n\ge n^4$ with $U_n>3U_{n-1}$ and $H(U)\le U/n^3$. By enlarging $U$ one can meet all three conditions along a sequence on which $H(U)/U\to0$. Put
\[
 d=1/n,\quad a=U-1,\quad
 q=\lfloor n(H(U)+2)\rfloor+1,\quad
 m=\lfloor U/\sqrt{\log n}\rfloor .
\]
The extra two units allow smoothing at both endpoints. Form the polynomial
\[
 A(z)=(1-z)^m C_{m,q}(z),\qquad
 C_{m,q}(z)=\sum_{j=0}^{q-1}\binom{m+j}{j}z^j,\qquad
 A(z)=\sum_{j=0}^{m+q-1}a_jz^j.
\]
The series for $(1-z)^{-m-1}$ shows that $A(z)\equiv(1-z)^{-1}\pmod {z^q}$. Thus $a_0,\ldots,a_{q-1}$ all equal $1$. For example, $m=q=2$ gives $(1-z)^2(1+3z)=1+z-5z^2+3z^3$. The first two coefficients specify the flat part, while the double zero at $1$ cancels the constant and linear moments. Let
\[
  r_n(u)=-\sum_{j=0}^{m+q-1}a_j\,
       \mathbf 1_{[a+jd,\,a+(j+1)d)}(u).
\]
On $[U-1,U+H(U)+1]$ this equals $-1$. Its support has length $(m+q)d=o(U)$. The supports are disjoint after discarding finitely many initial indices. The sum of the absolute coefficients is at most
\[
 2^m C_{m,q}(1)=2^m\binom{m+q}{q-1}\le 2^{2m+q}.
\]
Here $q=O(U/n^2+n)$ and $m=o(U)$, so the block height is $\exp(o(U))$.

For $|z|\le R$ the exact integral is
\[
 \Lapl r_n(z)=-\e^{-az}
  \left(\int_0^d \e^{-zv}\,dv\right)(1-\e^{-dz})^m C_{m,q}(\e^{-dz}).
\]
For each fixed $R>0$ we have $|1-\e^{-dz}|\le R\e^R/n$ and
$|C_{m,q}(\e^{-dz})|\le 2^{m+q}\e^{Rqd}$. Hence
\[
 \log\sup_{|z|\le R}|\Lapl r_n(z)|
       \le R U+O_R(m+q+1)-m\log n.
\]
The right side divided by $U$ tends to $-\infty$. In particular the block transforms sum uniformly on every compact disk, and their sum $E_0$ is entire. On $\Re z>0$ the disjoint-support sum $r=\sum_n r_n$ has $|r(u)|\le\exp(o(u))$. Absolute convergence there identifies $\Lapl r=E_0$.

Extend $r$ by zero to negative arguments. Let $\kappa$ be a nonnegative smooth probability density supported in $[-1/2,1/2]$ and set $b=1+\kappa*r$ on $[0,\infty)$. The convolution is smooth, retains the subexponential bound and gives $b=0$ on the required closed windows. Its perturbation is supported away from $0$, so the bilateral convolution identity on $\Re z>0$ yields $\Lapl b(z)=1/z+E(z)$, with $E(z)=E_0(z)\int\kappa(v)\e^{-zv}\,dv$ entire. Multiplying $b$ by $\e^{\beta u}$ shifts the pole to $\beta$. Multiplication by $\e^{\beta u}\cos(\gamma u)$ instead gives
\[
 \Lapl g(s)=\tfrac12\sum_{\pm}
    \left(\frac{1}{s-\beta\pm i\gamma}+E(s-\beta\pm i\gamma)\right).
\]
The envelopes imply the original global bound after adjusting $C_0$. On the chosen windows $J_\theta=0$.
\end{proof}

The same $b$ works for any finite real exponential polynomial $\sum_j c_j\e^{\rho_j u}$ with distinct exponents and conjugate data. Its transform retains every prescribed principal part. For membership in the source class it suffices here that $0<\Re\rho_j<2$ and the real residues are positive.

\paragraph{A finite-window obstruction.}
Fix $L>0$ and put $g_L(u)=\e^{\beta u}\mathbf 1_{u>L}$. Its transform is $\e^{-(s-\beta)L}/(s-\beta)$. Its pole, residue and global constant $C_0=1$ are independent of $L$. Every observation ending before $L$ is identical to an observation of the zero function. This rules out an onset depending only on those data. Quantitative bounds for the regular part or structural arithmetic data can supply additional information.

\section{From a flat interval to discrete primes}\label{sec:real}
Suppose $b$ is one of the smooth multipliers constructed here. We use three properties. Its Laplace transform is $1/s$ plus an entire function, its first two derivatives and the function itself are $O_\epsilon(\e^{\epsilon u})$ for every $\epsilon>0$, and it vanishes on the designated intervals. The multiplier in Section~\ref{sec:bare} has the derivative bounds because its final smoothing kernel is fixed. For part~1 of Theorem~\ref{thm:realize} use that construction with $\widetilde H(U)=\max(H(U),\sqrt U)$. This still has zero lower relative width.

Let $m_\rho$ denote the multiplicity of a distinct zero, and use distinct zeros in the following sum. Define
\[
 S(u)=\sum_\rho a_\rho\e^{\rho u},\qquad
 a_\rho=\frac{m_\rho}{\rho(1-\rho)},\qquad
 G_0=bS,\qquad D=G_0-G_0'.
\]
The product and its first two derivatives are $O_\epsilon(\e^{(B+\epsilon)u})$. All are real. The Laplace transform of $G_0$ is $\sum_\rho a_\rho/(s-\rho)$ plus an entire function. The coefficients were chosen so that $D'$ equals $\sum_\rho m_\rho\e^{\rho u}$ when $b=1$.

\para{Recovering a positive prime density}
Choose $u_0$ large, and put
\[
 q(u)=\mathbf1_{u\ge u_0}\frac{\e^u-D'(u)}u,\qquad
 p(u)=\sum_{k\le u/u_0}\frac{\mu(k)}{k^2}q(u/k).
\]
Take $q=0$ below the cutoff. Since $B<1$, for all large $u_0$ one has $\e^u/(2u)\le q(u)\le 2\e^u/u$ above the cutoff. The terms $k\ge2$ in $p$ have absolute sum at most $2\e^{u/2}\sum_{k\le u/u_0}1/k\,/u$. Increasing $u_0$ therefore gives $p\asymp\e^u/u$ above it and $p=0$ below it. The constants in this estimate can be chosen independently of further increases of the cutoff. M\"obius inversion gives $q(u)=\sum_k p(u/k)/k^2$. One factor $1/k$ is the prime-power weight, and the other is the density change under $u=kv$.

Let $P(x)=\int_0^{\log x}p(v)\,dv$. This is continuous, nondecreasing and unbounded with $P(1)=0$ and $P(x)\ll x/\log x$. Broucke and Vindas give strictly increasing discrete primes with $|\pi_{\mathcal P}(x)-P(x)|\le1$ and
\begin{equation}\label{bvbound}
 \left|\sum_{p_j\le x}p_j^{-it}-\int_1^x v^{-it}\,dP(v)\right|
 \ll \sqrt x+\sqrt{x\log(2+|t|)/\log(1+x)} .
\end{equation}
This is Theorem~1.2 of \cite{bv}. Only the bounded counting discrepancy is needed through the exact-divisor calculation below. Quantiles give this weaker property deterministically.

\para{Both errors and the exact divisor}
Partial summation of the primary discrepancy gives
$\sum_{p_j\le \e^v}\log p_j=\int_0^v t p(t)\,dt+O(v+1)$.
Both terms vanish for $0\le v<\min(u_0,\log p_1)$, since the discrete sequence has a least prime $p_1>1$. Summing at $v=u/k$ costs $O(1+u\log(2+u))$. The inversion for $q$ gives
\begin{equation}\label{psimodel}
 \psi(\e^u)=\int_0^u vq(v)\,dv+O(1+u\log(2+u))
           =\e^u-D(u)+O(1+u\log(2+u)).
\end{equation}
The finite integration constant is absorbed. Put $\Delta(x)=x-\psi(x)$ and $c=\int_1^\infty\Delta(y)y^{-2}dy$. This is absolutely convergent since $B<1$. Each prime power contributes $\log p\,(x/p^k-1)$ to $x\int_1^x\psi(y)y^{-2}\,dy$ when $p^k\le x$, so the integral is exactly $R(x)$. Thus
\[
 G(\e^u)=\e^u\int_u^\infty\Delta(\e^v)\e^{-v}dv
         =G_0(u)+O(1+u\log(2+u)).
\]
The second equality uses $(\e^{-v}G_0(v))'=-\e^{-v}D(v)$ and exponential decay of $\e^{-v}G_0(v)$. Both $G_0$ and $D$ vanish on the closed intervals. This proves \eqref{quiet}.

For $\Re s>1$ the Euler product yields $-\zeta'_{\mathcal P}/\zeta_{\mathcal P}=s\Lapl[\psi(\e^\cdot)](s)$. Since $\Lapl D=(1-s)\Lapl G_0+G_0(0)$, \eqref{psimodel} continues the logarithmic derivative as
\[
 \frac{1}{s-1}-\sum_\rho\frac{m_\rho}{s-\rho}+A(s),
 \qquad A\text{ holomorphic on }\Re s>0 .
\]
Indeed $-\rho(1-\rho)a_\rho=-m_\rho$. The error in \eqref{psimodel} contributes a holomorphic function throughout this half-plane. Take a primitive of $-A$ there and match the multiplicative constant in $\Re s>1$. This gives $\zeta_{\mathcal P}(s)=(s-1)^{-1}\prod_\rho(s-\rho)^{m_\rho}\exp A_1(s)$ with $A_1$ holomorphic. Its nonzero residue at $1$ is positive because $\zeta_{\mathcal P}(\sigma)>0$ for $\sigma>1$.

\para{Counting the generalized integers}
The reference prime-power density $(\e^u-1)/u$ gives the rational zeta function $s/(s-1)$ by Frullani's integral. On $\Re s\ge\sigma_0>B$, its difference from $q$ has bounded weighted $L^1$ norm, since $D'=O_\epsilon(\e^{(B+\epsilon)u})$. The continuous zeta is the rational reference times the exponential of that transform. For the primary discretization error integrate \eqref{bvbound} against $\sigma x^{-\sigma-1}dx$. This gives $O_{\sigma_0}(1+\sqrt{\log(2+|t|)})$ on $\sigma_0\le\sigma\le2$, since $\sigma_0>1/2$. This integral represents the continued difference of the primary Mellin transforms: its finite version is partial summation of $\int_1^X x^{-s}d(\pi_{\mathcal P}-P)$, with upper endpoint tending to zero. Its holomorphic continuation also follows from $s\int_1^\infty(\pi_{\mathcal P}-P)x^{-s-1}dx$. All terms with power $k\ge2$ are absolutely bounded on the strip since $2\sigma_0>1$ and the least prime sizes are bounded away from one. Exponentiation yields
\begin{equation}\label{subpoly}
 |\zeta_{\mathcal P}(\sigma+it)|\ll_{\sigma_0,\nu}(1+|t|)^\nu
 \quad(\sigma_0\le\sigma\le2,\ |t|\ge2,\ \nu>0).
\end{equation}

For clarity, let $N_1(x)=\int_1^xN(y)\,dy$. Inverting $\zeta_{\mathcal P}(s)x^{s+1}/(s(s+1))$ on the line $2$ gives $N_1(x)$, including the contribution of the integer $1$. Monotonicity places $N(x)$ between its two adjacent unit differences. Shift each difference to $\sigma_0\in(B,1)$. The pole at $1$ gives $ax+O(1)$. On the new line the difference of the two numerator powers is $O(x^{\sigma_0}\min(1+|t|,x))$, by differentiation and the triangle inequality. Splitting the absolutely convergent integral at $|t|=x$ and using \eqref{subpoly} bounds it by $O(x^{\sigma_0+\nu})$ for $0<\nu<1$. This proves the upper bound in part~1. The same reasoning applies to any rational reference of bounded degree-zero growth at large height if its logarithmic density difference has finite weighted $L^1$ norm on the strip and its only pole crossed is at $1$.

\section{What attainment of the integer exponent forces}
The proof of nonattainment uses a separate consequence of the ordinary endpoint estimate. Here the finite divisor permits us to isolate any one of its rightmost zeros.

\begin{proposition}\label{prop:detect}
Suppose a discrete prime system has the meromorphic divisor specified in Theorem~\ref{thm:realize} throughout $\Re s>0$, and $N(x)=ax+O(x^B)$. Center $G$ by removing the full contribution from $s=1$ in the inversion for $R$. For every $c_0>0$,
\[
 \liminf_{U\to\infty}\ \sup_{U\le u\le U+c_0\log(2+U)}
        \e^{-Bu}|G(\e^u)|\ \ge\ \max_{\Re\rho=B}|a_\rho|.
\]
For a system constructed in Section~\ref{sec:real}, this centering agrees with the integral defining $c$ there.
\end{proposition}

\begin{proof}
Partial summation gives $\zeta_{\mathcal P}(s)=as/(s-1)+s\int_1^\infty(N(x)-ax)x^{-s-1}dx$ on $\Re s>B$. Thus the holomorphic remainder is bounded by $C|s|/(\Re s-B)$. For $0<\delta<(1-B)/2$ and sufficiently large $|t|$, the disk about $2+it$ of radius $2-B-\delta/4$ is free of zeros and poles. Fix the branch of $\log\zeta_{\mathcal P}$ by its bounded Euler logarithm at the center. Its real part there and throughout the disk is bounded above by $C\log((2+|t|)/\delta)$. Borel--Carath\'eodory on the disk of radius $2-B-\delta/2$, followed by Cauchy's derivative bound on disks of radius $\delta/4$, gives uniformly for $B+\delta\le\sigma\le2$,
\[
 \left|\frac{\zeta'_{\mathcal P}}{\zeta_{\mathcal P}}(\sigma+it)\right|
 \ll \delta^{-2}\log((2+|t|)/\delta).
\]
At bounded heights the exact finite divisor gives $O(1+\delta^{-1})$ on the left vertical line. The threshold for large $|t|$ may depend on the finite divisor.

Invert $(-\zeta'_{\mathcal P}/\zeta_{\mathcal P})/[s(s-1)]$, the transform of $R(\e^u)$ obtained by integrating each prime-power term. Shifting to $B+\delta$ crosses the double pole at $1$, which contributes $\e^u(u-c)$. The strip bound makes the horizontal integrals tend to zero. The remaining integral is $O(\e^{(B+\delta)u}\delta^{-2}\log(2/\delta))$. For the earlier construction this selects its $c$ by uniqueness, since the remainder there was $O_\epsilon(\e^{(B+\epsilon)u})$. With $\delta=1/u$ we obtain
\[
                         \e^{-Bu}|G(\e^u)|\ll(1+u)^p
\]
for a fixed integer $p$. Its normalized transform has simple boundary poles at $i\Im\rho$ for the top zeros, with residues $a_\rho$ by the ramp transform.

Choose a top zero $\rho_*=B+i\gamma_*$, multiply the normalized function by $\exp(-i\gamma_*u)\overline{a_{\rho_*}}/|a_{\rho_*}|$, and isolate its constant term. For every other boundary frequency $\omega\ne0$, take a forward uniform average over $[0,2\pi/|\omega|]$. Under the Laplace transform a translation by $v$ multiplies the original transform by $\e^{sv}$ and adds an entire function from the finite initial segment. The averages therefore remove all other boundary poles while preserving the residue at zero. The real part $f$ of the result satisfies
\[
 |f(u)|\ll(1+u)^p,\qquad \Lapl f(s)=a_0/s+E(s),\qquad a_0=|a_{\rho_*}| ,
\]
where $E$ is holomorphic locally across the entire imaginary axis. If $L_{\rm av}$ is the sum of the averaging lengths, then $f(u)$ is at most the supremum of $\e^{-Bw}|G(\e^w)|$ over $u\le w\le u+L_{\rm av}$.

\para{Logarithmic visibility from a boundary pole} Given the polynomial envelope above and the local continuation of $E$ across each fixed frequency band, we show that $\sup_{[U,U+2h]} f\ge a_0-o(1)$ for the choice below. Fix $c_0$ and the envelope exponent $p$ first. The band will be fixed before $U$ tends to infinity. Put $h=c_0\log(2+U)/4$, $X=U+h$. Choose a fixed $T$ sufficiently large in terms of $p,c_0$. For $m=\lfloor Th/2\rfloor$ use the nonnegative kernel $K(v)=\sinc(Tv/m)^{2m}$, with $\sinc y=\sin(y)/y$. It is the characteristic function of the $2m$-fold convolution $Q$ of the uniform probability on $[-T/m,T/m]$. Its frequency support is $[-2T,2T]$. The $j$th distributional derivative of $Q$ has total variation at most $(m/T)^j$ for $j\le m$, by differentiating different factors.

Damping on the time half-line and letting the damping tend to zero gives
\[
 \int_0^\infty(f(u)-a_0)K(u-X)\,du
         =\int_{-2T}^{2T} \e^{itX}E(it)\,dQ(t).
\]
Here $m$ is fixed during removal of damping and $2m>p+1$ eventually, so both limits follow by dominated convergence. Compactness and holomorphy bound the $k$th derivative of $E(it)$ by $M k! r^{-k}$ on this fixed band. Put $\varphi(t)=E(it)$. In the distributional product rule for $(\varphi Q)^{(m)}$, the term with $j$ derivatives on $Q$ has variation at most $\binom mj M(m-j)!\,r^{-(m-j)}(m/T)^j$. Using $(m-j)!\le m^{m-j}$ and summing the binomial expansion, integration by parts against $\exp(itX)$ bounds the right side by $M[m(1/T+1/r)/X]^m=o(1)$.

For $|v|>h$ and $X+v\ge0$, $(1+X+v)^p\ll_p U^p(|v|/h)^p$. It follows that the contribution to the left side from $|u-X|>h$ is
\[
 \ll U^p\,\frac{h}{2m-p-1}\left(\frac{m}{Th}\right)^{2m}=o(1)
\]
since $m/(Th)\le1/2$ and $2m\ge Th-2$. It suffices to choose $T>4(p+1)/(c_0\log 2)$. On $|v|\le1/T$ the kernel is bounded below by a fixed positive constant, by the Taylor bound for $\sin y/y$ at zero. Thus $f\le a_0-\epsilon$ on $[U,U+2h]$ along any unbounded sequence would make the integral bounded above by a fixed negative number. The forward averages add at most $L_{\rm av}$, and $2h+L_{\rm av}\le c_0\log(2+U)$ eventually. Taking the maximum over top zeros proves the conclusion.
\end{proof}

The selected windows in part~1 of Theorem~\ref{thm:realize} have length at least $\sqrt U$. Estimate \eqref{quiet} makes their normalized ramp tend uniformly to zero. Proposition~\ref{prop:detect} therefore excludes $O(x^B)$ and completes part~1.

\begin{corollary}\label{cor:quiet}
Assume the same finite divisor and centering as in Proposition~\ref{prop:detect}. If $N(x)=ax+O(x^{\eta'})$ for some $\eta'<B$, then the normalized ramp cannot tend uniformly to zero on any sequence of intervals with starting points and lengths tending to infinity.
\end{corollary}
\begin{proof}
Choose $\sigma_1<B$ greater than $0$, $\eta'$ and the real part of every zero below $B$. Such a choice exists because the divisor is finite. At large heights the disk argument in Proposition~\ref{prop:detect}, using $\eta'$ in the zeta growth bound, now gives $O(\log(2+|t|))$ for the logarithmic derivative on $\sigma_1\le\Re s\le2$. All zeros have bounded height. Moving the ramp contour to $\sigma_1$ crosses the pole at $1$ and every top zero. Consequently
\[
 \e^{-Bu}G(\e^u)=\sum_{\Re\rho=B}a_\rho\e^{i\Im(\rho)u}
                   +O(\e^{-(B-\sigma_1)u}).
\]
The mean square of the finite sum on $[U,U+L]$ is $\sum|a_\rho|^2+O(1/L)$ uniformly in $U$, by integrating its distinct cross frequencies. The positive diagonal sum is independent of the starting point, and uniform convergence to zero would force the mean square to vanish in the limit. \end{proof}

\section{Attaining the integer exponent on shorter intervals}
We prove part~2 of Theorem~\ref{thm:realize}. To compare integer counts we need estimates on the \emph{absolute} change in prime density. The first construction permitted block heights as large as $\exp(o(U))$. We now build flat intervals with first and second derivatives of size only $(\log U)^{o(1)}$.

\para{A frequency gap and a flat arc}
For each $m\ge1$ there is a smooth real $2\pi$-periodic $V_m$ equal to $1$ on $[-1,1]$, with $\widehat V_m(k)=0$ for $|k|\le m$ and
\begin{equation}\label{Vm}
 \sum_k(1+|k|)^j|\widehat V_m(k)|\le C_j^m(1+m)^j,\qquad j=0,1,2 .
\end{equation}
Indeed, take the periodic sawtooth equal to $t$ on $(-\pi,\pi)$. Its distributional derivative has mean zero, is identically $1$ off the jump, and has bounded Fourier coefficients. Apply $\prod_{\ell=1}^m(1+\partial_t^2/\ell^2)$ to this derivative and convolve with $r=4m+8$ centered uniform probabilities of width $1/r$ and a smooth probability supported in $[-1/4,1/4]$. The convolution kernel is supported within $[-3/4,3/4]$. It preserves the value $1$ on the indicated arc. The differential factors kill the nonzero frequencies of modulus at most $m$. For $|k|>m$ the absolute Fourier coefficient is bounded by
\[
 C\frac{|k|^{2m}}{(m!)^2}\min\{1,(2r/|k|)^r\}.
\]
For $m<|k|\le2r$, use $m!\ge(m/\e)^m$. Above $2r$ factor out $(2r)^{2m}/(m!)^2$ and sum $(2r/|k|)^{r-2m}$ with the extra weight $(1+|k|)^j$. For the infinite tail, $\sum_{k>2r}(k/(2r))^{-(r-2m-j)}\le 1+2r/(r-2m-j-1)$ by integral comparison. The additional factor $O(r)$ is absorbed in $C_j^m$, giving \eqref{Vm}.

Choose centers $U=U_n$ along the given sequence with $H(U)=o(\phi)$, $\phi=\log\log(10+U)$. Put $L=\max(1,H(U),\sqrt\phi)$ and $m=\lceil\sqrt{L\phi}\rceil$. Then $m=o(\phi)$ and $\Omega=m/(8L)\to\infty$. Choose $U_n>3U_{n-1}$ and permit further thinning below. Let $w_U$ be the convolution of $\mathbf1_{[U-U/8,U+U/8]}$ with $\lfloor U/8\rfloor$ centered uniforms of width $1$ and one fixed smooth probability supported in $[-1/2,1/2]$. It is $1$ throughout $[U,U+L]$ eventually, has support in $[3U/4,5U/4]$, and has bounded derivatives through order two. Put
\[
 b(u)=1-\sum_n w_{U_n}(u)V_{m_n}\big((u-U_n-L_n/2)/(8L_n)\big).
\]
The blocks have disjoint supports and $b=0$ on $[U_n,U_n+L_n]$. On block $n$ the perturbation and its first two derivatives have a common bound $A_n=C^{m_n}(1+m_n)^2=(\log U_n)^{o(1)}$.

To verify entire continuation, every harmonic of $V_m$ after rescaling has frequency $|\xi|>\Omega$. On $|s|\le R$ and $\Omega>2R$, the transform of one unit uniform at $s-i\xi$ has modulus at most $4\e^{R/2}/\Omega$. The rectangle and final probability cost $O_R(U\e^{C_R U})$. Formula \eqref{Vm} therefore bounds the transform of the block on this disk by
\[
 O_R(U\e^{C_R U})\,C^m(C_R/\Omega)^{\lfloor U/8\rfloor}.
\]
For fixed $R$ this is at most $\e^{-2U}$ eventually. Normal convergence and agreement with the absolutely convergent integral on $\Re s>0$ prove $\Lapl b(s)=1/s+\text{entire}$.

\para{A reference system with the same zeros}
Use $b$ and $b=1$ in Section~\ref{sec:real}, with a common sufficiently large cutoff. Denote their complete prime-power densities by $q_1,q_0$ and their primary densities by $p_1,p_0$. For $b=1$ we have $D'=\sum_\rho m_\rho\e^{\rho u}$. Put $d=\sum_\rho m_\rho$. A continuous reference density for $q_0$ on the entire half-line is
\[
 q_*(u)=\frac{\e^u-\sum_\rho m_\rho\e^{\rho u}+(d-1)\e^{-u}}{u},\qquad
 Z_*(s)=\frac{\prod_\rho(s-\rho)^{m_\rho}}{(s-1)(s+1)^{d-1}} .
\]
The last term in the numerator of $q_*$ cancels its constant at $u=0$, including when there are repeated or nonreal zeros. Frullani's identity gives $\exp(\Lapl q_*(s))=Z_*(s)$ for $\Re s>1$. The difference from $q_0$ on $[0,u_0]$ is bounded and the tail difference is $O(\e^{-u}/u)$, so its transform is bounded on positive strips.

Write $p_{\rm c}=\min(p_0,p_1)$, $p_-=(p_0-p_1)_+$ and $p_+=(p_1-p_0)_+$. Select the common primes and the minus primes separately by \cite[Thm.~1.2]{bv}. A component of bounded total mass may be represented by the empty sequence; its counting and Fourier discrepancies are bounded. Together the two selections satisfy bounded counting discrepancy and \eqref{bvbound} for $p_0$. Repetitions in this intermediate system are counted with multiplicity. Using $Z_*$ in the proof of \eqref{subpoly} and in the adjacent-difference argument gives
\[
 N_*(x)=a_*x+O(x^\eta)\quad\text{for any fixed }\tfrac12<\eta<B.
\]
Indeed the rational factor is bounded at high imaginary part on every such strip; its zeros cause no problem in moving the contour of the zeta function itself.

The comparison below uses the actual common prime sequence in both Euler products. This cancels its whole contribution to their ratio, even when it has large variation on a block. Keep this sequence and discretize $p_+$ by quantiles of its cumulative distribution. Use positive quantile levels strictly below the total mass. Choose their common fractional offset so that no level equals the cumulative value at a common prime position. This excludes only countably many offsets and gives distinct primes with bounded discrepancy, also for a component of finite mass. The resulting desired system has the divisor and quiet errors by Section~\ref{sec:real}.

\para{Controlling the changed primes}
Off the blocks $q_1=q_0$. On the $n$th support,
$\e^{-Bu}|q_1(u)-q_0(u)|\ll A_n/u$, directly from the formula for $G_0$ and its two derivatives. The weighted integral over this support is $O(A_n)$. Choose the centers recursively so that the sum of these upper bounds on preceding supports is $o(\log U_n)$, for instance at most $\log U_n/n$. Since $A_n=(\log U_n)^{o(1)}$, on or just after block $n$ the mass accumulated through $v$ is at most the preceding sum plus $O(A_n)$. Here $v\ge3U_n/4$, so both terms are $o(\log(2+v))$. Between blocks the mass is constant. Thus the cumulative weighted variation up to $v$ is $o(\log(2+v))$. Its mass on $[v,v+1]$ is $O_\epsilon((1+v)^{-1+\epsilon})$. The same assertions hold for $|p_1-p_0|$: the $k=1$ term in M\"obius inversion is the displayed difference, and all $k\ge2$ terms after weighting are $O(\e^{-Bu/3})$ for large $u$, by $|q_1-q_0|\ll_\delta\e^{(B+\delta)u}$ with small $\delta$.

Let $\nu$ be the signed difference of the discrete prime-power measures of plus and minus primes, with weight $1/k$ at $k\log p$. For $\lambda(du)=\e^{-Bu}|\nu|(du)$ we claim
\begin{equation}\label{variation}
 \lambda([0,v])=o(\log(2+v)),\qquad
 \lambda([v,v+1])\ll_\epsilon(1+v)^{-1+\epsilon}.
\end{equation}
For the primary terms dominate by the sum of the plus and minus measures. Their continuous density sum is $|p_1-p_0|$. Bounded discrepancies and partial summation against $\e^{-Bu}$ add $O(1)$ cumulatively and $O(\e^{-Bv})$ on any unit interval. The terms $k\ge2$ on that interval have total weighted mass $O((1+v)\exp(-(B-1/2)v))$, since there are $O(v+1)$ possible powers and each uses primes of size at most $\e^{(v+1)/2}$. This proves \eqref{variation}.

\para{Sparse weighted convolution exponential} For the positive measure $\lambda$ in \eqref{variation}, the cumulative mass bound controls the sum over all convolution orders, while the local mass bound controls one large summand. Fix the desired $\epsilon>0$ before choosing the smaller exponent below. Let $\Lambda=\delta_0+\sum_{k\ge1}\lambda^{*k}/k!$, with additive convolution. It satisfies the same unit-interval upper bound as \eqref{variation}. In a sum in $[v,v+1]$ some coordinate is at least $v/k$. Conditional on the others, the corresponding coordinate is restricted to a unit interval starting at or beyond $v/k$, or a subinterval of one. There are $k$ choices, and all other coordinates are at most $v+1$. For $0<\epsilon'<\min(\epsilon,1)$ this gives
\[
 \lambda^{*k}([v,v+1])\ll_{\epsilon'} k^2(1+v)^{-1+\epsilon'}
                                      \lambda([0,v+1])^{k-1}.
\]
Writing $M=\lambda([0,v+1])$, one has $\sum_{k\ge1} k^2 M^{k-1}/k!=(1+M)\exp M$, including at $M=0$. After division by $k!$ and summation, the additional factor is at most a constant times $(1+\lambda([0,v+1]))\exp(\lambda([0,v+1]))=(1+v)^{o(1)}$.

Put $\xi=\delta_0+\sum_{k\ge1}\nu^{*k}/k!$. Its weighted variation is dominated by $\Lambda$. The common discrete primes cancel exactly in the ratio of the Euler products. By convolution of the integer measures, or uniqueness of Laplace transforms on $\Re s>1$,
\[
 N(\e^u)=\int_{[0,u]}N_*(\e^{u-v})\,d\xi(v).
\]
The main coefficient is $a=a_*\int_0^\infty\e^{-v}d\xi(v)>0$ because the additional factor is the exponential of a finite real integral. After removing $a\e^u$ the error is bounded by a constant times
\[
 \e^{Bu}\left(\int_{(u,\infty)}\e^{-(1-B)(v-u)}d\Lambda(v)
             +\int_{[0,u]}\e^{-(B-\eta)(u-v)}d\Lambda(v)\right).
\]
Sum in unit intervals using \eqref{variation} for $\Lambda$. In the second integral the part $v\le u/2$ is exponentially small up to polynomial factors. The remainder gives $O_\epsilon(\e^{Bu}(1+u)^{-1+\epsilon})$.

Corollary~\ref{cor:quiet} rules out any exponent below $B$: the enlarged quiet intervals have lengths tending to infinity and their normalized ramp tends uniformly to zero. This completes Theorem~\ref{thm:realize}.

\section{Scope, further extensions, and assurance}
\para{Scope and further directions}
For the full transform class the prescribed-width criterion is exact. For a finite Beurling divisor with an attained integer bound $O(x^B)$, Proposition~\ref{prop:detect} forces a visible ramp on each fixed positive multiple of $\log U$. Part~2 of Theorem~\ref{thm:realize} gives counterexamples when the lower relative width at scale $\log\log U$ is zero. The behavior between those scales remains open here. The constructions select a sequence of centers and rely on generalized primes; they imply no comparable suppression in the ordinary primes. Related active work on generalized zeta growth is described in \cite{broucke,localmethod}.

\para{Research standard, status and verification}
The AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6, editorial edition 2, is the author's published research and verification protocol \cite{aimr}. Theorems~\ref{thm:bare} and \ref{thm:realize}, Proposition~\ref{prop:detect} and Corollary~\ref{cor:quiet} have candidate status on the written-proof route. Section~\ref{sec:bare} proves the fixed-width implication directly using the high-derivative method of \cite{lean}.

\para{AI assistance}
Robert Barritz directed the research. Claude Fable proposed the question. Codex developed the proofs, ran the checks and drafted the paper. Claude Opus 5.5 and GPT-6 Astra Pro reviewed the proofs. No human mathematical examination is recorded.

\para{Tools and computational resources}
Python exact integers and rational arithmetic on a local Windows workstation checked shifted cell moments, prime-power inversion, signed convolution and the compensating comparison factor. These are finite tests. The discrete prime sequences are existence constructions using \cite{bv}.

\para{Reproducibility and supporting material}
The source and checks accompany this paper in \nolinkurl{landau-beurling-windows-v1-support.zip}. Open \texttt{README.md} for the claim map and the \emph{Verification and Reproducibility Report} at \texttt{verification/report.pdf}. The original source links, exact queries, check program and expected outputs are included.

\para{Reuse and declarations}
The author's original text, code and data are offered under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}. Cited works and third-party software retain their applicable rights.

\para{Corrections}
Identify the version and the affected statement at \url{https://tally.so/r/XxVr7O}. Substantive corrections are linked to the affected edition under the author's protocol.

\end{document}